\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\title[Eigenvaluations of plane Keller maps]{Divisorial Eigenvaluations and the Topological Degree of Plane Keller Maps}
\author{Ryosuke Adachi}
\date{December 22, 2026}
\begin{document}
\begin{abstract}
Every dominant polynomial map of the complex affine plane with first dynamical
degree greater than one has an eigenvaluation: a valuation centered at infinity
that the map preserves up to scaling. Favre and Jonsson showed that a map with a
divisorial eigenvaluation of positive skewness and zero thinness would be a
counterexample to the plane Jacobian conjecture. They suspected that no such
eigenvaluation exists, and we confirm this suspicion. By a theorem of Zhang, the
topological degree of a Keller map of the plane is at most its first dynamical
degree. We also prove that this inequality is strict for every noninvertible
Keller map. Both proofs compare the skewness and thinness of a valuation with
those of its preimages.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Let $F$ be a dominant polynomial self-map of $\mathbb C^2$, and let $\deg F$ be
the larger degree of its two components. The \emph{first dynamical degree} of
$F$ is $\lambda_1=\lim_{n\to\infty}(\deg F^n)^{1/n}$. Favre and Jonsson study the
growth of $\deg F^n$ through the action $(F_*\nu)(R)=\nu(R\circ F)$ of $F$ on
valuations $\nu\colon\mathbb C[x,y]\to(-\infty,+\infty]$ \cite{FJ07,FJ11}. Here
valuations are written additively and are zero on nonzero constants, and we
consider those \emph{centered at infinity}, that is, negative on some
polynomial. Such a valuation is \emph{divisorial} if it is a positive multiple of
the order of vanishing $\operatorname{ord}_E$ along an irreducible curve $E$ at
infinity in a smooth compactification of $\mathbb C^2$. For example, $-\deg$ is
the order of vanishing along the line at infinity in $\mathbb P^2$.

If $\lambda_1>1$, then $F$ has an \emph{eigenvaluation}, a valuation $\nu$
centered at infinity with $F_*\nu=\lambda_1\nu$ \cite[Proposition~2.3]{FJ11}.
Unless $F$ is conjugate to a skew product, Favre and Jonsson use $\nu$ to find a
local normal form of $F$ at a fixed point at infinity \cite[Theorem~7.7]{FJ07}.
They simplify this form further, except when $\nu$ is divisorial with positive
\emph{skewness} $\alpha(\nu)$ and zero \emph{thinness} $A(\nu)$, two numerical
invariants of $\nu$. They suspect that this case ``may in fact never appear''
\cite[Remark~7.8]{FJ07}.

The exceptional case is related to the Jacobian conjecture. A \emph{Keller map}
is a polynomial self-map of $\mathbb C^2$ whose Jacobian determinant is a nonzero
constant, and the plane Jacobian conjecture asserts that every Keller map is
invertible. Favre and Jonsson later proved that a map with $\lambda_1>1$ and an
eigenvaluation of positive skewness and zero thinness is a noninvertible Keller map
\cite[Proposition~2.8]{FJ11}. So the conjecture, which remains open, would imply
that the exceptional case never appears. We prove this without assuming the
conjecture.

\subsection{Results}\label{subsec:results}
Let $E$ be an irreducible curve at infinity in a smooth compactification of
$\mathbb C^2$, and let $b_E>0$ be the order of the pole along $E$ of a general
affine function. From now on, divisorial valuations are normalized, that is, of
the form $\nu_E=b_E^{-1}\operatorname{ord}_E$. The skewness and the thinness of $\nu_E$ are
\[
 \alpha(\nu_E)=\frac{(\check E\cdot\check E)}{b_E^2}
 \qquad\text{and}\qquad
 A(\nu_E)=\frac{1+\operatorname{ord}_E(dx\wedge dy)}{b_E},
\]
where $\check E$ is the divisor supported at infinity that has intersection number
one with $E$ and zero with every other curve at infinity. Both numbers depend only
on $\nu_E$ and agree with those of \cite[Section~1.3]{FJ11}. In particular,
$A(\nu_E)=0$ means that the form $dx\wedge dy$ has a simple pole along $E$.

\begin{theorem}\label{thm:divisorial}
Let $F$ be a dominant polynomial self-map of $\mathbb C^2$, and let
$\lambda>1$. There is no divisorial valuation $\nu$ with $F_*\nu=\lambda\nu$,
$\alpha(\nu)>0$ and $A(\nu)=0$.
\end{theorem}

Our second theorem concerns all noninvertible Keller maps. Let $\lambda_2$ be
the \emph{topological degree} of $F$, the number of preimages of a general point. Favre and Jonsson
proved that $\lambda_1\le\lambda_2$ if $F$ has a divisorial eigenvaluation
\cite[Proposition~2.6]{FJ11}. For a Keller map, a theorem of Zhang \cite{Zhang}
gives the opposite inequality $\lambda_2\le\lambda_1$ (\cref{subsec:earlier}).
So a Keller map with a divisorial eigenvaluation satisfies $\lambda_1=\lambda_2$.
We prove that equality does not occur for noninvertible Keller maps, whatever the
type of the eigenvaluation.

\begin{theorem}\label{thm:degrees}
Every noninvertible Keller map of $\mathbb C^2$ satisfies $\lambda_2<\lambda_1$.
\end{theorem}

In particular, a noninvertible Keller map has no divisorial eigenvaluation. This
gives a second proof of \cref{thm:divisorial} (\cref{rem:second}). The strict
inequality uses more than the fact that $F$ is \'etale. An \'etale
endomorphism of the simply connected affine surface $x^2y=z^2-1$ can have
$\lambda_1=\lambda_2>1$ (\cref{rem:surface}). We do not decide whether
noninvertible Keller maps of $\mathbb C^2$ exist.

Both proofs compare the skewness and the thinness of a divisorial valuation with
those of its preimages under a noninvertible Keller map $F$. The thinness of the
preimages is controlled by ramification indices, because the Jacobian determinant
is constant. If the eigenvaluation has positive skewness, we compare at one
suitably chosen valuation. The inequality is strict because $F$ maps some curve
at infinity onto a curve in $\mathbb C^2$. If the skewness is zero, we use the
iterates of $F$ and valuations close to the eigenvaluation.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Eigenvaluations.} The tree of valuations at infinity, its
parameterizations by skewness and thinness, and the action of polynomial maps on
it are due to Favre and Jonsson \cite{FJ07,FJ11}. Our proofs use their theory and
add the comparison of the two parameterizations under pullback. Abboud extends the theory to a class of normal affine
surfaces and proves $\lambda_1\le\lambda_2$ for divisorial eigenvaluations there
\cite[Lemma~12.21]{Abboud}. We know of no earlier proof of
\cref{thm:divisorial}.

\emph{Field degrees of Keller maps.} For a Keller map $F=(F_1,F_2)$, the
topological degree is the degree of the field extension
$\mathbb C(x,y)/\mathbb C(F_1,F_2)$. Zhang proves that it is at most
$\min(\deg F_1,\deg F_2)$ \cite{Zhang}. Applied to $F^n$, this gives
$\lambda_2^n\le\deg F^n$ for all $n$, so $\lambda_2\le\lambda_1$. If $F$ is
noninvertible and $F_1$ and $F_2$ are monic in $y$ of degrees $d_1,d_2>1$ in $y$,
Xu states the stronger bound $\lambda_2<d_1d_2/(d_1+d_2)$
\cite[Corollary~5.2]{Xu}. The right side is at least $\min(d_1,d_2)/2$, so this
bound improves on the smaller of $d_1$ and $d_2$ by at most a factor of two. Such
a factor disappears when we take $n$-th roots of bounds for $F^n$. We do not know
how to derive the strict inequality of \cref{thm:degrees} from either bound. We know of no earlier proof of \cref{thm:degrees}.

\emph{Small topological degree.} Maps with $\lambda_2<\lambda_1$ are said to have
small topological degree, and their dynamics is studied by Diller, Dujardin and
Guedj \cite{DDG}. For polynomial maps of $\mathbb C^2$ of this kind, Favre and
Jonsson construct a nonzero continuous plurisubharmonic function $G^+$ with
$G^+\circ F=\lambda_1G^+$ \cite[Theorem~D]{FJ11}. By \cref{thm:degrees}, their
construction would apply to every counterexample to the plane Jacobian conjecture.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:pullback} recalls the facts on valuations that we use and computes the
pullback of the class of a divisorial valuation under a Keller map.
\Cref{sec:skewness} treats eigenvaluations of positive skewness and proves
\cref{thm:divisorial}. \Cref{sec:degrees} treats those of skewness zero and
completes the proof of \cref{thm:degrees}.

\subsection{Notation}\label{subsec:notation}
We use the notation of \cite{FJ11}. An \emph{admissible compactification} of
$\mathbb C^2$ is a smooth projective surface that contains $\mathbb C^2$ and has a
birational morphism to $\mathbb P^2$ that is an isomorphism over $\mathbb C^2$.
A \emph{prime} is an irreducible curve at infinity in an admissible
compactification, and primes that define the same valuation are identified. We
write $J_F$ for the Jacobian determinant of $F$, and $\lambda_1$ and $\lambda_2$
always refer to the map denoted by $F$.

\subsection{AI disclosure}
This paper was prepared with the help of GPT-6.3 Astra, Claude Opus 5.6 and
Claude Fable 5.2.

\section{Pullback of divisorial classes}\label{sec:pullback}
We first recall the tree of valuations at infinity and the classes attached to
its points, and then compute how a Keller map pulls these classes back.

\subsection{Valuations and classes}\label{subsec:valuations}
For a prime $E$ of an admissible compactification $X$, let $b_E$, $\nu_E$ and
$\check E$ be as in \cref{subsec:results}, with $\check E$ taken on $X$. Put
$a_E=1+\operatorname{ord}_E(dx\wedge dy)$, so that $A(\nu_E)=a_E/b_E$.

Let $\mathcal V_0$ be the set of valuations $\nu$ with
$\min\{\nu(x),\nu(y)\}=-1$. It is a tree for the
order in which $\mu\le\nu$ means $\mu(R)\le\nu(R)$ for every polynomial $R$. Its
root is $-\deg$, and any two elements $\mu$ and $\nu$ have a minimum $\mu\wedge\nu$.
The elements of $\mathcal V_0$ are divisorial, irrational, infinitely singular
or curve valuations \cite[Section~1.2]{FJ11}. The first two types are called
\emph{quasimonomial}. They are the monomial valuations at the intersection of
two primes, together with the valuations $\nu_E$.

Skewness and thinness extend to $\mathcal V_0$
\cite[Section~1.3]{FJ11}. The skewness is strictly decreasing with
$\alpha(-\deg)=1$, the thinness is strictly increasing with $A(-\deg)=-2$, and both
are continuous on segments where they are finite \cite[Theorem~A.3]{FJ07}. Let
$\mathcal V_1\subset\mathcal V_0$ be the subtree defined by $\alpha\ge0$ and
$A\le0$
\cite[Section~1.4]{FJ11}. It contains no curve valuation \cite[Theorem~A.7]{FJ07}. We use the following two facts.
\begin{enumerate}[label=\textup{(V\arabic*)}]
\item\label{fact:poly} If $\nu\in\mathcal V_1$ and $R$ is a nonconstant polynomial, then
$-\nu(R)\ge\alpha(\nu)\deg R$ \cite[Theorem~A.7(ii)]{FJ07}.
\item\label{fact:pencil} A quasimonomial valuation in $\mathcal V_1$ of skewness zero is
divisorial and has negative thinness \cite[Section~1.4]{FJ11}.
\end{enumerate}

A \emph{Weil class} is a family of numerical classes of $\mathbb R$-divisors, one on each
admissible compactification, compatible with pushforward. It is a
\emph{Cartier class} determined on an admissible compactification $X$ if its members on the compactifications
dominating $X$ are the pullbacks of its member on $X$. A Weil class and a Cartier class have
an intersection number \cite[Section~A.1]{FJ11}. Each $\nu\in\mathcal V_0$ has a Weil class $Z_\nu$, which is a
Cartier class if $\nu$ is divisorial, and
\begin{equation}\label{eq:intersection}
 (Z_\mu\cdot Z_\nu)=\alpha(\mu\wedge\nu)
\end{equation}
if $\mu$ or $\nu$ is divisorial \cite[Lemma~A.2]{FJ11}. For a prime $E$ of $X$, the class
$b_EZ_{\nu_E}$ is determined on $X$ by the divisor $\check E$. For $c>0$, put $Z_{c\nu}=cZ_\nu$. A dominant
polynomial map $F$ acts on Weil classes by $F_*$ and on Cartier classes by $F^*$. These
actions are adjoint to each other, and $F_*Z_\nu=Z_{F_*\nu}$ if $F_*\nu$ is centered at infinity
\cite[Section~A.3]{FJ11}.

\subsection{The pullback formula}\label{subsec:pullback}
Let $E$ and $E'$ be primes. We say that $F$ \emph{maps $E$ onto $E'$} if
$F_*\operatorname{ord}_E=e\operatorname{ord}_{E'}$ for a positive integer $e$. A
lift of $F$ to suitable admissible compactifications then maps $E$ onto $E'$, with
ramification index $e$. \Cref{lem:jacobian} is the divisorial case of
\cite[Lemma~7.6]{FJ07}, which is stated there without a detailed proof.

\begin{lemma}\label{lem:jacobian}
Let $F$ be a dominant polynomial self-map of $\mathbb C^2$ that maps a prime $E$
onto a prime $E'$ with ramification index $e$. Then
\[
 a_E+\operatorname{ord}_E(J_F)=e\,a_{E'} .
\]
\end{lemma}

\begin{proof}
Choose local coordinates $(u,v)$ at a general point of $E$ and $(t,s)$ at its
image with $E=\{u=0\}$ and $E'=\{t=0\}$. Then $dx\wedge dy$ is a unit times
$t^{a_{E'}-1}dt\wedge ds$ near the image. The lift of $F$ pulls $t$ back to a
unit times $u^e$, and $s$ to a function whose restriction to $E$ is not
constant. So $F^*(dx\wedge dy)$ vanishes along $E$ to order
$e(a_{E'}-1)+e-1=e\,a_{E'}-1$. Since $F^*(dx\wedge dy)=J_F\,dx\wedge dy$, this order is
also $\operatorname{ord}_E(J_F)+a_E-1$.
\end{proof}

If $F$ is proper, Favre and Jonsson write $F^*Z_\nu$ as a positive combination
of the classes of the preimages of $\nu$ under the normalized action
\cite[Proposition~A.7]{FJ11}. A noninvertible Keller map is not proper, and
further terms appear.

\begin{lemma}\label{lem:pullback}
Let $F$ be a noninvertible Keller map, and let $E'$ be a prime with
$\nu_{E'}\in\mathcal V_1$ and $\alpha(\nu_{E'})>0$. Let $E_1,\dots,E_r$ be the
primes that $F$ maps onto $E'$, with ramification indices $e_i$ and residue
degrees $f_i$. Then $\lambda_2\ge2$,
\begin{equation}\label{eq:indices}
 \sum_{i=1}^re_if_i=\lambda_2,\qquad a_{E_i}=e_i\,a_{E'} ,
\end{equation}
and there are primes $D_1,\dots,D_q$, with $q\ge1$, and real numbers $c_j>0$
such that
\begin{equation}\label{eq:pullback}
 F^*Z_{\nu_{E'}}=\sum_{i=1}^r\frac{f_ib_{E_i}}{b_{E'}}Z_{\nu_{E_i}}+\sum_{j=1}^qc_jZ_{\nu_{D_j}} .
\end{equation}
\end{lemma}

\begin{proof}
Let $K=\mathbb C(x,y)$, and let $F^*K\subset K$ be the image of the embedding
$R\mapsto R\circ F$, a subfield over which $K$ has degree $\lambda_2$.
Regard $\operatorname{ord}_{E'}$ as a valuation of $F^*K$ through this embedding. A
valuation of $K$ that extends it is negative on one of the components of $F$, so it is
centered at infinity. It is discrete, and its residue field is finite over that of
$\operatorname{ord}_{E'}$. So it is a positive multiple of $\operatorname{ord}_E$ for a prime
$E$. These extensions are therefore given by the primes $E_i$, and the first identity in \eqref{eq:indices} is the fundamental
identity for a discrete valuation in a finite extension of fields of characteristic zero. The
second identity is \cref{lem:jacobian}, since $J_F$ is constant.

Choose admissible compactifications $X$ and $X'$ such that $E'$ is a prime of
$X'$, every $E_i$ is a prime of $X$, and $F$ lifts to a morphism $G\colon X\to X'$.
The residue degree $f_i$ is the degree of $G|_{E_i}\colon E_i\to E'$, so $G_*E_i=f_iE'$.
Then $F^*Z_{\nu_{E'}}$ is determined on $X$. For a prime $E$ of $X$, we have
$(F^*Z_{\nu_{E'}}\cdot E)=(Z_{\nu_{E'}}\cdot G_*E)$, and there are three cases.
\begin{itemize}
\item If $G(E)$ is a point, the intersection number is zero.
\item If $G(E)$ is a prime of $X'$, the intersection number is $f_i/b_{E'}$ if $E=E_i$, and zero if
$G(E)\ne E'$.
\item If $G(E)$ is the closure of a curve $\{R=0\}$ in $\mathbb C^2$ with $R$
irreducible, the intersection number is a positive multiple of $-\nu_{E'}(R)$ \cite[proof of
Lemma~A.3]{FJ11}. By \ref{fact:poly}, it is positive.
\end{itemize}
Let $D_j$ be the primes in the third case. With suitable $c_j>0$, both sides of
\eqref{eq:pullback} have the same intersection number with every prime of $X$.
The primes span the numerical classes on $X$, and the intersection form is
nondegenerate, so \eqref{eq:pullback} holds.

We now show that $\lambda_2\ge2$. If $\lambda_2=1$, then $F$ is a birational morphism. A
Keller map has finite fibers, so $F$ is an open immersion by Zariski's main
theorem. Its image is affine, so the complement of the image in $\mathbb C^2$ is
empty or a curve $\{R=0\}$. In the second case, $R\circ F$ would be a nonconstant
unit of $\mathbb C[x,y]$. So $F$ is invertible, a contradiction.

Finally, suppose that there is no $D_j$. Then every prime of $X$ is mapped by $G$
into $X'\setminus\mathbb C^2$ or to a point. So there is a finite set
$\Sigma\subset\mathbb C^2$ with
$G^{-1}(\mathbb C^2\setminus\Sigma)\subset\mathbb C^2$, and $F$ restricts to a
proper local isomorphism
$\mathbb C^2\setminus F^{-1}(\Sigma)\to\mathbb C^2\setminus\Sigma$. This is a
finite covering. Its source is connected, because $F^{-1}(\Sigma)$ is finite, and its
target is simply connected. Hence $\lambda_2=1$, a contradiction.
\end{proof}

\section{Eigenvaluations of positive skewness}\label{sec:skewness}
In this section we bound the topological degree by the eigenvalue of a valuation
of positive skewness, and deduce \cref{thm:divisorial}.

Let $F=(F_1,F_2)$ be a dominant polynomial self-map of $\mathbb C^2$. For
$\nu\in\mathcal V_1$, put $d(F,\nu)=-\min\{\nu(F_1),\nu(F_2)\}$. This number is positive,
and $F_\bullet\nu=d(F,\nu)^{-1}F_*\nu$ belongs to $\mathcal V_1$
\cite[Proposition~2.2]{FJ11}. The function
$d(F,\cdot)$ is continuous on segments \cite[Proposition~7.2]{FJ07}. Every segment in $\mathcal V_1$ that starts at $-\deg$
is a finite union of segments on each of which $F_\bullet$ is a monotone
homeomorphism onto its image \cite[Theorem~7.4]{FJ07}.

\begin{proposition}\label{prop:positive}
Let $F$ be a noninvertible Keller map, and let $\nu_*\in\mathcal V_1$ satisfy
$F_*\nu_*=\lambda\nu_*$ with $\lambda>1$ and $\alpha(\nu_*)>0$. Then
$\lambda_2<\lambda$.
\end{proposition}

\begin{proof}
We first show that $A(\nu_*)=0$. If $\nu_*=\nu_E$ for a prime $E$, then
\cref{lem:jacobian} gives $a_E=\lambda a_E$, so $a_E=0$. Otherwise, $F_\bullet$ is a
monotone homeomorphism of a segment $[\mu,\nu_*]$ with $\mu<\nu_*$ onto a segment with
end $\nu_*$. For a divisorial $\nu\in[\mu,\nu_*]$, \cref{lem:jacobian} says that
$A(\nu)=d(F,\nu)A(F_\bullet\nu)$. Both sides are continuous on $[\mu,\nu_*]$, so $A(\nu_*)=\lambda A(\nu_*)$. As $\lambda>1$, this gives $A(\nu_*)=0$.

\emph{Choice of $\nu'$.} Put $\rho=-A/\alpha$ on the segment
$I=[-\deg,\nu_*]$. This function is defined and continuous, because
$\alpha\ge\alpha(\nu_*)>0$ on $I$. It is nonnegative, with $\rho(-\deg)=2$ and
$\rho(\nu_*)=0$. We claim that $\rho$ attains its maximum $M$ at a divisorial
valuation $\nu'\ne\nu_*$. Choose a divisorial $\nu_0\in I$ such that $\rho<2$ on
$[\nu_0,\nu_*]$, taking $\nu_0=\nu_*$ if $\nu_*$ is divisorial. The maximum is attained on
$[-\deg,\nu_0]$. Let $X$ be an admissible compactification with a prime that
defines $\nu_0$. The primes $E$ of $X$ with $\nu_E\in[-\deg,\nu_0]$ form a chain in
which consecutive primes intersect \cite[Section~1.3]{FJ11}. Let $E$ and $H$ be
consecutive. The segment between $\nu_E$ and $\nu_H$ consists of the
normalizations of the monomial valuations with weights $s,t\ge0$ at the point
$E\cap H$. On these monomial valuations, the extensions of $-A$ and $\alpha$ that are
homogeneous of degree one are
\[
 -(sa_E+ta_H)\qquad\text{and}\qquad
 s\,b_E\,\alpha(\nu_E)+t\,b_H\,\alpha(\nu_H) .
\]
It suffices to prove this for rational $s$ and $t$, because both functions are
continuous. The monomial valuation $\nu$ with weights $s,t$ is then a positive
multiple of a divisorial valuation. For $A$, the formula follows by blowing up
intersection points. For $\alpha$, let $E_0$ be the prime of $X$ that defines
$\nu_0$. By \eqref{eq:intersection}, a prime $G$ of the chain has the coefficient
$(\check E_0\cdot\check G)=b_{E_0}b_G\alpha(\nu_G)$ in $\check E_0$. Since
$b_{E_0}Z_{\nu_0}$ is determined on $X$ by $\check E_0$, and the pairing of $Z_\nu$
with a divisor at infinity in $X$ is the value of $\nu$ on a local equation of the
divisor \cite[Lemma~A.2]{FJ11}, we get
$(Z_\nu\cdot Z_{\nu_0})=s\,b_E\,\alpha(\nu_E)+t\,b_H\,\alpha(\nu_H)$. The left side
is the extension of $\alpha$ at $\nu$, because the normalization of $\nu$ is at
most $\nu_0$. So $\rho$ takes values between $\rho(\nu_E)$ and
$\rho(\nu_H)$ on the segment, and its maximum on $[-\deg,\nu_0]$ is attained at $\nu_E$ for a
prime $E$ of the chain. As $M\ge2>\rho(\nu_*)$, this proves the claim.

\emph{Comparison.} Let $E'$ be a prime with $\nu'=\nu_{E'}$. Then
$A(\nu')=-M\alpha(\nu')<0$, and \cref{lem:pullback} applies. Put
$w_i=f_ib_{E_i}/b_{E'}$ and $\nu_i=\nu_{E_i}$. By \eqref{eq:indices},
$A(\nu_i)=e_ia_{E'}/b_{E_i}<0$ and
\begin{equation}\label{eq:thinness-sum}
 \sum_iw_i\lvert A(\nu_i)\rvert=\lambda_2\lvert A(\nu')\rvert .
\end{equation}
Since $A$ is increasing and $\nu_i\wedge\nu_*\in I$,
\begin{equation}\label{eq:compare}
 \lvert A(\nu_i)\rvert\le\lvert A(\nu_i\wedge\nu_*)\rvert
 \le M\alpha(\nu_i\wedge\nu_*) .
\end{equation}
Now intersect \eqref{eq:pullback} with $Z_{\nu_*}$. By
adjointness, the left side gives
$(Z_{\nu'}\cdot F_*Z_{\nu_*})=\lambda\alpha(\nu'\wedge\nu_*)=\lambda\alpha(\nu')$.
On the right side, each prime $D_j$ contributes at least $c_j\alpha(\nu_*)>0$, and $q\ge1$. Hence
\begin{equation}\label{eq:skewness-sum}
 \sum_iw_i\alpha(\nu_i\wedge\nu_*)<\lambda\alpha(\nu') .
\end{equation}
By \eqref{eq:thinness-sum}, \eqref{eq:compare} and \eqref{eq:skewness-sum},
$\lambda_2\lvert A(\nu')\rvert<M\lambda\alpha(\nu')=\lambda\lvert A(\nu')\rvert$,
so $\lambda_2<\lambda$.
\end{proof}

\begin{proof}[Proof of \cref{thm:divisorial}]
Suppose that $\nu$ is a divisorial valuation with $F_*\nu=\lambda\nu$,
$\alpha(\nu)>0$ and $A(\nu)=0$. Then $\nu=\nu_E$, where we may take $E$ to be a prime.
So $\nu\in\mathcal V_1$. Since $F_*\operatorname{ord}_E=\lambda\operatorname{ord}_E$ and
$\operatorname{ord}_E$ takes the value one, $\lambda$ is an integer, and $F$ maps $E$ onto
$E$ with ramification index $\lambda$. Since $a_E=0$, \cref{lem:jacobian} gives
$\nu(J_F)=0$, and \ref{fact:poly} shows that $J_F$ is constant. It is nonzero
because $F$ is dominant. So $F$ is a Keller map.

The number $\lambda$ is the ramification index of $\operatorname{ord}_E$ over
its restriction to $F^*\mathbb C(x,y)$, a subfield over which $\mathbb C(x,y)$ has degree
$\lambda_2$. Hence $\lambda\le\lambda_2$, as in \cite[Proposition~2.6]{FJ11}. Since $\lambda>1$, it
follows that $\lambda_2>1$, so $F$ is not invertible, and \cref{prop:positive} gives
$\lambda_2<\lambda$. This is a contradiction.
\end{proof}

\section{Dynamical degrees of Keller maps}\label{sec:degrees}
We now prove \cref{thm:degrees}. When the eigenvaluation has skewness zero, we
apply \cref{lem:pullback} to iterates of $F$ and intersect with the class of a smaller valuation.

\begin{lemma}\label{lem:iterates}
Let $F$ be a noninvertible Keller map, and let $\mu,\nu'\in\mathcal V_1$ have
positive skewness, with $\nu'$ divisorial and $A(\nu')<0$. Then, for every
$n\ge1$,
\[
 \lambda_2^n\lvert A(\nu')\rvert\le\frac{2}{\alpha(\mu)}\,(Z_{\nu'}\cdot F^n_*Z_\mu) .
\]
\end{lemma}

\begin{proof}
The iterate $F^n$ is a noninvertible Keller map of topological degree
$\lambda_2^n$. Apply \cref{lem:pullback} to $F^n$ and $\nu'$. With $\nu_i$ and $w_i$ defined for $F^n$ as in
the proof of \cref{prop:positive}, we have
$\sum_iw_i\lvert A(\nu_i)\rvert=\lambda_2^n\lvert A(\nu')\rvert$ and
$-2\le A(\nu_i)<0$. The primes $D_j$ contribute positive terms to
$(F^{n*}Z_{\nu'}\cdot Z_\mu)$, and
$(Z_{\nu_i}\cdot Z_\mu)=\alpha(\nu_i\wedge\mu)\ge\alpha(\mu)$ for every $i$. Hence
\[
 \lambda_2^n\lvert A(\nu')\rvert\le2\sum_iw_i
 \le\frac{2}{\alpha(\mu)}\,(F^{n*}Z_{\nu'}\cdot Z_\mu),
\]
and the claim follows by adjointness.
\end{proof}

\begin{lemma}\label{lem:eigenvaluation}
Let $F$ be a dominant polynomial self-map of $\mathbb C^2$ with $\lambda_1>1$. There is
$\nu_*\in\mathcal V_1$ with $F_*\nu_*=\lambda_1\nu_*$ and one of the following properties.
\begin{enumerate}
\item\label{eigen:interior} The valuation $\nu_*$ is quasimonomial with $\alpha(\nu_*)>0$.
\item\label{eigen:end} There is $\nu_0<\nu_*$ in $\mathcal V_1$ such that $F_\bullet$ maps
$[\nu_0,\nu_*]$ into itself and preserves the order there, and
$F_\bullet^n\nu_0$ increases to $\nu_*$ as $n\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \cite[Theorems~4.5 and~7.4]{FJ07}, $F_\bullet$ has a fixed point
$\nu_*\in\mathcal V_1$ that is either not an end (a maximal element) of $\mathcal V_1$, or a
strongly attracting end in the sense of \cite[Section~4.1]{FJ07}. In the first case, $\nu_*$ is quasimonomial, and
$\alpha(\nu_*)>0$ because the quasimonomial valuations of skewness zero in
$\mathcal V_1$ are ends of $\mathcal V_1$
\cite[Theorem~A.7]{FJ07}. In the second case, by the definition of a strongly
attracting end and the proof of \cite[Theorem~4.5]{FJ07}, there is
$\nu_0<\nu_*$ such that $F_\bullet$ is a homeomorphism of $[\nu_0,\nu_*]$ onto a
subset of this segment and $F_\bullet\nu>\nu$ for $\nu_0\le\nu<\nu_*$. This
gives~\ref{eigen:end}, since $\nu_*$ is the only fixed point on the segment.

It remains to show that $d(F,\nu_*)=\lambda_1$. For $\nu\in\mathcal V_1$,
\ref{fact:poly} and $\nu\ge-\deg$ give
\begin{equation}\label{eq:growth}
 \alpha(\nu)\deg F^n\le d(F^n,\nu)\le\deg F^n .
\end{equation}
In case~\ref{eigen:interior}, take $\nu=\nu_*$ and use
$d(F^n,\nu_*)=d(F,\nu_*)^n$. In case~\ref{eigen:end}, take $\nu=\nu_0$, which has
$\alpha(\nu_0)>\alpha(\nu_*)\ge0$. Then
$d(F^n,\nu_0)=\prod_{k<n}d(F,F_\bullet^k\nu_0)$, and its $n$-th root tends to
$d(F,\nu_*)$ by continuity. In both cases, \eqref{eq:growth} gives the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:degrees}]
Let $F$ be a noninvertible Keller map. Then $\lambda_2\ge2$ by
\cref{lem:pullback}, applied to the line at infinity in $\mathbb P^2$. We have
$F^n_*(-\deg)=(\deg F^n)\,\nu$ with $\nu\in\mathcal V_0$, and $\alpha((-\deg)\wedge\nu)=1$. So
\cref{lem:iterates} with $\mu=\nu'=-\deg$ gives $\lambda_2^n\le\deg F^n$. Hence
$\lambda_1\ge\lambda_2>1$, and \cref{lem:eigenvaluation} gives an eigenvaluation
$\nu_*$. If $\alpha(\nu_*)>0$, the theorem follows from \cref{prop:positive}.

Suppose that $\alpha(\nu_*)=0$. If $\nu_*$ were quasimonomial, then by \ref{fact:pencil}
it would be $\nu_E$ for a prime $E$ with $a_E<0$. Then
\cref{lem:jacobian} would give $a_E=\lambda_1a_E$, which is impossible since $\lambda_1>1$. So $\nu_*$ is infinitely
singular, and case~\ref{eigen:end} of \cref{lem:eigenvaluation} holds. Replacing $\nu_0$ by
a valuation in $[\nu_0,\nu_*)$ keeps the properties in~\ref{eigen:end}. We can therefore
assume that $d(F,\cdot)$ is constant on $[\nu_0,\nu_*]$ \cite[p.~339]{FJ07}. Then
\begin{equation}\label{eq:orbit}
 F^n_*\nu_0=\lambda_1^nF_\bullet^n\nu_0\qquad(n\ge1).
\end{equation}

Let $m$ be the multiplicity on $\mathcal V_0$ \cite[Definition~A.2]{FJ07}. It is
nondecreasing with values in the positive integers and infinity. By
\cite[Theorem~A.3]{FJ07},
\begin{equation}\label{eq:integral}
 A(\nu)=-2-\int_{-\deg}^{\nu}m\,d\alpha .
\end{equation}
The function $m$ is unbounded on $[\nu_0,\nu_*)$. Indeed, let $p$ be the
center of $\nu_*$ on the line at infinity in $\mathbb P^2$. The multiplicity of
valuations centered at $p$ defined in \cite[Section~3.4]{FJ04} is lower semicontinuous and is
infinite at $\nu_*$ \cite[Propositions~3.37 and~3.38]{FJ04}, so it is unbounded on
the segment. Near $\nu_*$, the function $m$ is the product of this multiplicity and a
number that is at least one \cite[Proposition~3.65]{FJ04}. Hence $m$ is unbounded as well.

Put $C=2/\alpha(\nu_0)$. Choose a divisorial $\nu'\in(\nu_0,\nu_*)$ with
$m(\nu')>C$. Then $\alpha(\nu')>0$ and $A(\nu')<0$. Since $A(\nu_*)\le0$ and
$\alpha(\nu_*)=0$, \eqref{eq:integral} gives
\[
 \lvert A(\nu')\rvert\ge-\int_{\nu'}^{\nu_*}m\,d\alpha\ge m(\nu')\alpha(\nu') .
\]
Choose $n$ with $F_\bullet^n\nu_0>\nu'$. By \eqref{eq:orbit} and
\eqref{eq:intersection}, $(Z_{\nu'}\cdot F^n_*Z_{\nu_0})=\lambda_1^n\alpha(\nu')$.
So \cref{lem:iterates} with $\mu=\nu_0$ gives
\[
 \lambda_2^n\,m(\nu')\alpha(\nu')\le\lambda_2^n\lvert A(\nu')\rvert
 \le C\lambda_1^n\alpha(\nu') .
\]
As $m(\nu')>C$, we obtain $\lambda_2^n<\lambda_1^n$, that is,
$\lambda_2<\lambda_1$.
\end{proof}

\begin{remark}\label{rem:second}
\Cref{thm:degrees} gives a second proof of \cref{thm:divisorial}. Let $\nu$ be as
in \cref{thm:divisorial}. Then $\nu\in\mathcal V_1$ and
$d(F^n,\nu)=\lambda^n$, and \eqref{eq:growth} gives $\lambda=\lambda_1$. So $F$ is
a noninvertible Keller map \cite[Proposition~2.8]{FJ11}. The existence of a
divisorial eigenvaluation implies $\lambda_1\le\lambda_2$
\cite[Proposition~2.6]{FJ11}, which contradicts \cref{thm:degrees}. The proof
of \cite[Proposition~2.6]{FJ11} applies to every divisorial valuation $\nu$ with
$F_*\nu=\lambda_1\nu$, so a noninvertible Keller map has no divisorial
eigenvaluation at all.
\end{remark}

\begin{remark}\label{rem:surface}
The plane cannot be replaced by an arbitrary smooth affine surface in
\cref{thm:degrees}. Let $T_d$ and $U_{d-1}$ be the Chebyshev polynomials of
the first and second kind. For $d\ge2$, the map
$(x,y,z)\mapsto(xU_{d-1}(z),y,T_d(z))$ is an \'etale endomorphism of the simply
connected surface $x^2y=z^2-1$
\cite[Example~2.11, Theorem~D and Example~4.3]{DuboulozPalka}. It is
\'etale because it multiplies the nowhere vanishing form $x^{-2}dx\wedge dz$ by
$d$. It has topological degree $d$, and its $n$-th iterate is the map of the same
form with $d^n$ in place of $d$. The leading forms of $xU_{d^n-1}(z)$ and
$T_{d^n}(z)$ are not divisible by $x^2y$, so the $n$-th iterate has degree $d^n$
when the degree of a regular function is the least degree of a polynomial in
$x,y,z$ that represents it. Hence $\lambda_1=\lambda_2=d$.
\end{remark}

\end{document}